\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdftitle={Smooth embeddings and the digit alphabet of a continued-fraction Cantor set},pdfauthor={Tuomas Peronvuo}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\da}{\dim_{\mathrm A}}
\newcommand{\Hdim}{\dim_{\mathrm H}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Smooth embeddings and the digit alphabet\\of a continued-fraction Cantor set}
\author{Tuomas Peronvuo}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $K_A$ consist of the real numbers in $(0,1)$ whose regular continued fractions use a finite alphabet $A$ of at least two digits. We give a finite decision procedure for the existence of a $C^1$ diffeomorphism carrying $K_A$ into $K_D$. If there is no such embedding, the intersections $K_A\cap f^{-1}(K_D)$ have a uniform Assouad dimension gap below $\dim_{\mathrm H}K_A$. At equal Hausdorff dimension, an embedding exists exactly when $A=D$. Every $C^1$ self-embedding is a finite prefix replacement on the set. There is no congruence condition on either alphabet. We combine the closed-set theorem of Benoist and Quint with a calculation on conjugate gap endpoints and recovery of the individual digits from multipliers of periodic points.
\end{abstract}
\section{Statements}

For a finite $A\subset\{1,2,\ldots\}$ of cardinality at least two put
\[
 K_A=\{[0;a_1,a_2,\ldots]:a_j\in A\},\qquad
 I_A=[\min K_A,\max K_A],\qquad \delta_A=\Hdim K_A .
\]
An embedding is the restriction of a $C^1$ interval diffeomorphism defined on a neighborhood of $I_A$, with image of $K_A$ contained in the indicated target. All such diffeomorphisms have nonvanishing derivative. Write $A\preccurlyeq D$ if an embedding into $K_D$ exists. Let $m(B)$ be the absolute determinant of a primitive integral representative of $B\in\PGL_2(\Q)$. Put
\[
 g_A=\gcd\{a-a':a,a'\in A\},\qquad N=\max D .
\]
A prefix replacement changes a finite beginning of the digit string and leaves the infinite suffix untouched.

\begin{thm}\label{main}
For every pair of finite alphabets as above the following hold.
\begin{enumerate}
\item Every embedding is rational projective on each member of a finite partition into digit cylinders. Its branch matrices satisfy
\[
                   m(B)\le 4(N+2)g_A^4 .
\]
Existence of an embedding is decidable by a finite procedure on the two alphabets.
\item If $A\not\preccurlyeq D$, then some $\eta(A,D)>0$ satisfies
\[
          \da(K_A\cap f^{-1}(K_D))\le\delta_A-\eta(A,D)
\]
for every $C^1$ interval diffeomorphism $f$ defined on a neighborhood of $I_A$, with no containment assumption.
\item If $\delta_A=\delta_D$, then $A\preccurlyeq D$ if and only if $A=D$. Every self-embedding acts by finitely many prefix replacements. Its image is relatively clopen.
\end{enumerate}
\end{thm}

Here $\da E$ is the infimum of $s\ge0$ for which $E$ in any ball of radius $R$ can be covered by at most $C(R/r)^s$ balls of radius $r$, uniformly for $0<r<R\le 1$. The exponent gap in part 2 is independent of $f$. The covering constant may depend on $f$. By using the inverse if necessary, the gap applies below the smaller dimension whenever the smaller set does not embed in the larger. Indeed, extend $f|_{I_A}$ by the tangent lines at the two endpoints to get a globally bi-Lipschitz $C^1$ diffeomorphism. Its inverse is defined on $I_D$, and bi-Lipschitz maps preserve Assouad dimension. No numerical comparison of Hausdorff dimensions is needed by the decision procedure.

The compactness argument in Section~3 handles arbitrary finite alphabets without any congruence restriction. The elementary shears in that argument can have step $g_A$ in place of one. This change requires a separate argument to decide which self-embeddings occur. The determinant test based on attaining a specified congruence for a convergent need not apply to a sparse alphabet. Our proof instead uses actual complementary intervals of the Cantor set.

\section{Cylinder geometry}

Write $T_a=\left(\begin{smallmatrix}0&1\\1&a\end{smallmatrix}\right)$ and $P(u)=T_{a_1}\cdots T_{a_j}$ for a word $u$, with empty product the identity. Matrices act by fractional linear maps. The cylinder $[u]_A=P(u)K_A$ has hull $P(u)I_A$. If the bottom row of $P(u)$ is $(q_-,q_u)$, then $0\le q_-\le q_u$, and
\[
 \frac{1}{4q_u^2}\le |P(u)'(t)|\le \frac{1}{q_u^2}\quad(0\le t\le1),
 \qquad q_u q_v\le q_{uv}\le 2q_u q_v .
\]
In particular $\lambda_u=q_u^{-2}$ decreases exponentially with the length, by Fibonacci growth. Ratios for a single appended digit are bounded below by $(1+\max A)^{-2}$. The first-level hulls have positive gaps since $I_A$ is a compact subinterval of $(0,1)$. Their minimum gap is denoted by $\Delta_A$. Gaps between distinct children of $u$ are at least $\Delta_A\lambda_u/4$.

We record the regularity estimates used below. There is a probability $\mu_A$ on $K_A$ with
\begin{equation}\label{reg}
   \mu_A([u]_A)\asymp_A\lambda_u^{\delta_A},\qquad
   \mu_A(B(x,t))\asymp_A t^{\delta_A}\quad(x\in K_A,\ 0<t\le1).
\end{equation}
Indeed, for $s\ge0$, the sums $Z_j=\sum_{|u|=j}\lambda_u^s$ satisfy
$4^{-s}Z_iZ_j\le Z_{i+j}\le Z_i Z_j$. Thus $j^{-1}\log Z_j$ has a limit, continuous and strictly decreasing in $s$ by the exponential bounds on $q_u$. At its unique zero, $1\le Z_j\le4^s$ by taking multiples of $j$. Assign level-$j$ masses proportional to $\lambda_u^s$ and take a weak limit. The product bounds give the cylinder estimate with $s$. Stopping at the first $\lambda_u\le t$ gives cylinders of comparable size with mutual separation $\gg_A t$. This proves the ball estimate and identifies $s=\delta_A$ by the mass bound and cylinder covers. In particular Hausdorff measure in dimension $\delta_A$ is positive, finite, and comparable with $\mu_A$ on the set.

\section{Rationality and an effective determinant bound}

Take an embedding $f$. After an integral reflection of the target we may assume $f'>0$, using $-K_D$ if necessary. Put $G=\SL_2(\R)$, $\Gamma=\SL_2(\Z)$, $X=G/\Gamma$. For each $x\in K_A$ let $A_x$ be the determinant-one upper triangular matrix with positive diagonal giving the affine map $t\mapsto f(x)+f'(x)(t-x)$. For an even-length prefix $u$ of $x$ put
\[
        Z_u(x)=P(u)^{-1}A_x^{-1}\Gamma .
\]

\begin{lem}\label{compact}
For all sufficiently deep even prefixes the lattices $Z_u(x)$ belong to the compact set $C$ of unimodular lattices with shortest vector at least $[2(N+2)]^{-1/2}$. Also
\begin{equation}\label{var}
      P(u)^{-1} A_y^{-1}A_x P(u)=1+o(1)\qquad(x,y\in[u]_A)
\end{equation}
uniformly as $|u|\to\infty$.
\end{lem}
\begin{proof}
Write $x=P(u)t$ with $t\in K_A$, and $e=f'(x)^{-1/2}$. If $(p,q)^{\mathsf T}=A_xP(u)w$ is a nonzero integer vector, the bottom row and the determinant with $A_xP(u)(t,1)^{\mathsf T}$ give
\[
 |q|\le\sqrt2\,e q_u\norm w,\qquad
 |p-q f(x)|\le\frac{\sqrt2\,\norm w}{e q_u}.
\]
For $q\ne0$, $|q|\,|p-q f(x)|\ge1/(N+2)$ by the elementary convergent error formula and Legendre's criterion, reducing the fraction first. This also applies after reflection. For $q=0$, the second estimate suffices at large depth. Compactness follows by Mahler's criterion.

In coordinates translated by $x$, the upper triangular matrix $A_y^{-1}A_x$ has diagonal $1+o(1)$ and upper entry $o(|x-y|)$ by uniform differentiability. With $U_x$ denoting translation, $P(u)^{-1}U_x\operatorname{diag}(1/q_u,q_u)$ ranges over a compact subset of $G$. Indeed the first column is bounded by the entries of $P(u)$ divided by $q_u$, and the second uses $P(u)^{-1}(x,1)^{\mathsf T}=(t,1)^{\mathsf T}/(q_-t+q_u)$. The diagonal conjugation amplifies the upper entry by $q_u^2$, which proves \eqref{var}.
\end{proof}

Define
\[
 S=\{z\in C:P(v)^{-1}z\in C\text{ for every even word }v\text{ on }A\}.
\]
The inverse even words form a Zariski dense semigroup. In fact the group they generate contains $U_{g_A}$ and its transpose $L_{g_A}$ by taking ratios of two-digit products sharing one digit, then using B\'ezout. These give both full unipotent groups in the Zariski closure. The Zariski closure of the semigroup contains its generated group, since the closure of the positive powers of any element contains its inverse. The compact set $S$ is closed and forward invariant. By Benoist and Quint \cite[Corollaire 1.2(b)]{BQ}, it is finite since $X$ is noncompact. The group generated by the even words therefore permutes $S$.

Each lift $H$ of a point $H\Gamma\in S$ is projectively rational. The stabilizer has finite index in the generated group. It contains positive powers of parabolics fixing the three distinct points $0,\infty,g_A$ (translate the first fixed point by $U_{g_A}$). Conjugating these powers by $H^{-1}$ gives integral parabolics. Thus $H^{-1}$ maps three rational projective points to rational projective points, as required.

\begin{lem}\label{height}
Every lift $H$ of $S$ satisfies $m(H)\le4(N+2)g_A^4$.
\end{lem}
\begin{proof}
Put $g=g_A$, $m=m(H)$. The lattice is $m^{-1/2}B\Z^2$ for a primitive integral $B$ of determinant $m$. The lattice $B\Z^2$ contains $m\Z^2$ and a primitive vector $w$ by Smith normal form. Choose an integral $w'\ne0$ congruent to $w\bmod g^2$ with both coordinates of absolute value at most $g^2$, using $(1,0)^{\mathsf T}$ if $g=1$.

We show that some product $\gamma$ of the two shears $U_g,L_g$ and their inverses satisfies $w'\in\gamma B\Z^2$. Work modulo each prime power $p^e\Vert m$. If $p\nmid g$, the two shears generate the full special linear group over this local ring by elementary row operations. When $w'$ is nonzero modulo $p^e$, write it as a power of $p$ times a vector with a unit coordinate. Send $w$ to that vector and take the required multiple. If $w'$ is zero locally there is no condition.

For $p\mid g$, the generated group contains $\operatorname{diag}(u,u^{-1})$ for each $u\equiv1\bmod g^2$ in the ring. Indeed set $u=1+st$ with $s,t$ multiples of $g$ and use
\[
 U_s L_t U_{-s/u} L_{-tu}=\operatorname{diag}(u,u^{-1}).
\]
Choose the diagonal to make a unit coordinate of $w$ equal to the corresponding coordinate of $w'$. Correct the other coordinate by a shear whose parameter is a multiple of $g$. Here both operations are possible by the congruence modulo $g^2$. Each local shear can be made the identity on the other prime powers by the Chinese remainder theorem on its exponent. These operations produce $\gamma$, since inclusion modulo $m$ suffices. The transformed lattice represents another member of $S$. Its shortest length is at most $\sqrt2\,g^2/\sqrt m$, so the definition of $C$ gives the bound.
\end{proof}

\begin{proof}[Recovery of the branches]
As $|u|\to\infty$ the distance of $Z_u(x)$ to $S$ tends to zero uniformly. In fact for each fixed even $v$ one may change $x$ to a point of $[uv]_A$ without affecting a subsequential limit at $u$, by \eqref{var}. The translate of that limit by $P(v)^{-1}$ lies in $C$. Thus every limit belongs to $S$.

Write $Z_u(x)=\exp(V_u(x))s_u(x)$ in disjoint small exponential charts about the finite set $S$, with $V_u(x)\to0$ uniformly. For any two-digit extension $v$ along $x$, uniqueness in these charts gives, eventually and uniformly,
\[
 s_{uv}=P(v)^{-1}s_u,\qquad V_{uv}=P(v)^{-1}V_uP(v).
\]
Hence $W=P(u)V_uP(u)^{-1}$ is independent of depth along $x$ from some fixed depth on. It annihilates $(x,1)^{\mathsf T}$ since $\norm{P(u)}=O(q_u)$ and $\norm{P(u)^{-1}(x,1)^{\mathsf T}}=O(1/q_u)$. It follows that
\[
           H=\exp(-W) A_x^{-1}
\]
sends $f(x)$ to $x$ and is a lift of $P(u)s_u\in S$.

For a fixed sufficiently deep $u$ the center $s_u$ is constant throughout the cylinder by \eqref{var}. The lifts $\exp(-V_u(x))P(u)^{-1}A_x^{-1}$ of this center coincide there. Indeed their pairwise ratios, in the order $H_1H_2^{-1}$ for these lifts, are uniformly near the identity by \eqref{var}, while the finitely many stabilizers are discrete. Multiplication on the left by $P(u)$ gives a single $H$ throughout this cylinder. Thus $f$ agrees there with $H^{-1}$. Refining the partition avoids poles on the hulls, since rational poles miss $K_A$. Inversion and undoing the possible reflection preserve the primitive absolute determinant. Lemma~\ref{height} proves the required bound.
\end{proof}

\section{A finite decision procedure}\label{decision}

Write $\ell=|I_A|$ and $H_*=4(N+2)g_A^4$. For a projective map on a closed interval with no pole let its distortion be the ratio of the maximum to the minimum absolute derivative on that interval. Strip a target digit $a\in D$ whenever the current image of $I_A$ lies in $T_a I_D$, by postcomposing with $T_a^{-1}$. This process is unambiguous and finite since the original image has positive length and target cylinders shrink uniformly.

For $R\ge1$ let $\mathcal L_R$ consist of the primitive integral projective maps $B$ of height $m(B)\le H_*$ such that
\begin{itemize}
\item the pole misses $I_A$ and $B I_A\subset I_D$,
\item the image is in no single first-level target hull and has length at least $\Delta_D$,
\item the distortion on $I_A$ is at most $R$.
\end{itemize}
This is an effectively enumerable finite list. In fact $|B'|\ge\Delta_D/(R\ell)$, so for $B(t)=(at+b)/(ct+d)$ both $|ct+d|$ and $|at+b|$ at the two endpoints are at most $\sqrt{H_*R\ell/\Delta_D}$. Linear interpolation bounds every entry by
\begin{equation}\label{entries}
             \frac{2}{\ell}\sqrt{H_* R\ell/\Delta_D}.
\end{equation}
All endpoints used here are rational projective images of period-two quadratic irrationals, so all comparisons can be exact.

Start separately at each $B\in\mathcal L_{32}$. For each reachable state $C$, and each $a\in A$, take $C T_a$, strip all possible target digits, and require the resulting matrix to lie in $\mathcal L_{512}$. If any test fails reject this start. Otherwise add the result as a state, identifying projectively equal maps. Accept a start when all transitions close. The answer is affirmative precisely when some start is accepted.

\begin{proof}
Given an embedding, the branch result with precomposition by a source prefix supplies a rational projective embedding $B_0$ on all of $K_A$ without a pole on $I_A$. Precompose further by a deep prefix $P(u)$ so that $B_0$ has distortion at most two on $P(u)I_A$. The new distortion is at most eight. Strip a maximal target prefix. Its inverse has distortion at most four on the corresponding hull. The two endpoints now belong to distinct first-level target cylinders, since they belong to the target set and no more digits can be stripped. This gives a start in $\mathcal L_{32}$, since unimodular pre- and postcomposition preserve the height.

At a later step the state is $P(v)^{-1}BP(u')$ with $B$ the fixed start. The entire interval $BP(u')I_A$ lies in $P(v)I_D$. Its endpoints again strip to points in different first-level target cylinders. The distortion is at most $4\cdot32\cdot4$. Thus all tests pass.

Conversely, an infinite input along an accepted path yields a nested sequence of output hulls containing the image of the input point under the start. The total output length must grow without bound. Otherwise after the last output a fixed inverse prefix acts on input images shrinking to a point, contradicting the lower bound $\Delta_D$ for state image lengths. The point therefore maps into $K_D$. The start gives the required embedding.
\end{proof}

This proves decidability. The list bound is deliberately coarse. It is also possible to give short positive certificates consisting only of a finite closed graph of states with the interval and output conditions just proved.

\section{Failure of embedding forces a dimension gap}

Let $E_f=K_A\cap f^{-1}(K_D)$. Suppose $A\not\preccurlyeq D$. We claim there is a fixed $k$ so that for each $f$, every sufficiently deep source cylinder $[u]_A$ has a descendant at relative depth $k$ missing $E_f$.

Otherwise there are $f_j,u_j$ for which every relative depth-$j$ descendant meets $E_{f_j}$, and the distortion of $f_j$ on $P(u_j)I_A$ tends to one. Indeed each $f_j$ witnessing failure at depth $j$ has arbitrarily deep such cylinders. Write $P_j=P(u_j)$ and let
\[
       B_j=\{t\in K_A:f_j(P_jt)\in K_D\}.
\]
These compact sets approach $K_A$ in Hausdorff distance by the descendant assumption. Their hulls $J_j$ approach $I_A$. Take the longest common target prefix $v_j$ for the images of their two endpoints. The images of all of $B_j$ then share this prefix by monotonicity and cylinder separation.

Let $F_j$ be the affine interpolant of $f_j$ on $P_jJ_j$. The maps
\[
                  R_j=P(v_j)^{-1}F_jP_j
\]
are projective, with distortion at most 16 on $J_j$ and image length between $\Delta_D$ and one. They approximate $P(v_j)^{-1}f_jP_j$ uniformly on $J_j$ with error $o(1)$. Indeed the interpolation error before applying $P(v_j)^{-1}$ is $o(1)$ times the length of $f_j(P_jJ_j)$, by the distortion assumption. Its inverse-prefix image has length at most one, with distortion at most four.

Normalize the absolute determinant of $R_j$ to one. The argument for \eqref{entries} bounds all entries uniformly since $|J_j|\to\ell>0$. The denominators on $J_j$ are bounded away from zero by the upper derivative bound $16/|J_j|$. A convergent subsequence therefore yields a nonsingular projective map without pole on $I_A$. Approximation on $B_j$ and closedness give $R(K_A)\subset K_D$ for the limit $R$. This contradiction proves the claim.

By \eqref{reg}, loss of a depth-$k$ descendant removes at least a fraction $c=c(A,k)>0$ of any parent mass. For a sufficiently deep cylinder $[u]_A$ of scale $\lambda_u$, stop its descendants at scale $r<\lambda_u$. Since successive scale ratios are bounded below, each stopping word uses at least $c_A\log(\lambda_u/r)$ more digits. The mass of stopping cylinders meeting $E_f$ is therefore at most
\[
           C_A\mu_A([u]_A)(r/\lambda_u)^{\eta}
\]
for some $\eta>0$ depending only on the alphabets. More explicitly, set $\theta=(1+\max A)^{-2}$. The first $\lfloor\log(\lambda_u/r)/(k\log(1/\theta))\rfloor$ complete blocks each lose a fraction at least $c$. One may take
\[
  \eta=\min\left(\frac{\delta_A}{2},
                  \frac{-\log(1-c)}{k\log(1/\theta)}\right).
\] Each stopping cylinder has mass $\gg_A r^{\delta_A}$. To cover a ball of radius $R$, first stop at scale $R$. Only a bounded number of these cylinders meet the ball by separation. The preceding estimate gives $O_f((R/r)^{\delta_A-\eta})$ covering intervals of length $O(r)$, with the finitely many shallow levels absorbed in the constant. This proves part 2.

\section{A local equivalence at equal dimension}

\begin{lem}\label{onto}
Suppose $\delta_A=\delta_D$ and a rational projective $B$ without pole on $I_A$ maps $K_A$ into $K_D$. Then $B K_A$ contains a target cylinder.
\end{lem}
\begin{proof}
The image has positive $\mu_D$-measure by bi-Lipschitz continuity on the hull and \eqref{reg}. For a target word $v$ consider
\[
 E_v=\{t\in K_D:P(v)t\in B K_A\}.
\]
Only finitely many different sets $E_v$ occur. To see this, stop source prefixes $u$ at the first $q_u\ge q_v$. Then $q_u\asymp_A q_v$. For a meeting pair choose $t\in K_A$, $s\in K_D$ with $BP(u)t=P(v)s$. Every entry of $P(v)^{-1}B P(u)$, using a fixed integral representative of $B$, is bounded in terms of $A,D,B$. Indeed $P(u)$ has columns of size $O(q_u)$ within $O(1/q_u)$ of the line of $(P(u)t,1)^{\mathsf T}$, by unimodularity and the convergent formula. After applying $B$ the approximating line is that of $(P(v)s,1)^{\mathsf T}$. The inverse $P(v)^{-1}$ has norm $O(q_v)$ and sends this last vector to one of size $O(1/q_v)$. This proves the entry bound. Each $E_v$ is thus a union from the finite list of sets $K_D\cap P(v)^{-1}BP(u)K_A$, using projective images.

Along some prefixes the relative $\mu_D$-mass of $BK_A$ tends to one by cylinder differentiation, or by the martingale convergence theorem. Bounded distortion and \eqref{reg} give $\mu_D(E_v)\to1$ along them. Finiteness and closedness imply that some $E_v$ equals $K_D$.
\end{proof}

\section{Gap endpoints force unimodularity}

For this section use the same alphabet $A$ on both sides. Put $l=\min A$, $M=\max A$, $I_A=[\alpha,b]$. By alternating monotonicity,
\[
 b=[0;\overline{l,M}],\qquad \alpha=[0;\overline{M,l}]=lb/M,
 \qquad b^2+Mb=M/l .
\]
These are quadratic irrationals. Write a star for conjugation in their common real quadratic field. Then $b^*=-M-b$ and $\alpha^*=-l-\alpha$.

\begin{lem}\label{self}
If a rational projective $B$ embeds $K_A$ into itself, then $m(B)=1$.
\end{lem}
\begin{proof}
By Lemma~\ref{onto} a target cylinder is contained in the image. Choose a sufficiently deep source cylinder whose image lies in that target cylinder. Every gap inside the chosen source cylinder maps to an actual complementary gap of $K_A$. Indeed the endpoints map to $K_A$, and any intervening point of $K_A$ would lie in the target cylinder and therefore have a preimage in the source gap. This property persists on all descendants.

For consecutive digits $a,a+d$ in $A$, $d>0$, the first-level gap between their hulls has endpoints $T_a b$ and $T_{a+d}\alpha$. In coordinates $C_a(x)=1/x-a$ these become $b$ and $d+\alpha$. Every complementary gap in $I_A$ is the image of one such gap by some $P(u)$, by the cylinder construction. For the two endpoints $X,Y$ consider the invariant
\[
             \frac{(X-Y)(X^*-Y^*)}{(X-X^*)(Y-Y^*)}.
\]
It is unchanged by a rational projective map (by the difference formula) and by exchanging $X,Y$. For the gap above its value is
\[
       \frac{(b-\alpha-d)(-M+l-b+\alpha-d)}
                  {(M+2b)(l+2\alpha)}.
\]
The numerator is a constant plus $d^2+(M-l)d$. Hence $d$ is determined, even if several gaps have the same digit difference.

Fix the gap for $a=l$ and the next larger digit $l+d$. For every prefix $u$ extending the chosen source cylinder, write the image gap as the gap at prefix $v$ for digits $a',a'+d$. Then
\[
              C_{a'}P(v)^{-1} B P(u) C_l^{-1}
\]
permutes $b,d+\alpha$. If it fixes both, it fixes their conjugates as well and is the identity. This proves unimodularity in that case. Suppose therefore it always swaps them. A swapping matrix is unique since it also exchanges their conjugates. Explicitly it is represented by
\[
        F=\begin{pmatrix}k&1-kd\\1&-k\end{pmatrix},
        \qquad k=\frac{M(d-l)}{M+l}.
\]
Indeed $b(d+\alpha)=1+(d-l)b=k(b+d+\alpha)+1-kd$. The trace is zero. The map has no pole on the interval between these endpoints, since all the intervening coordinate changes are defined on the corresponding closed gaps. Thus it is decreasing and
\begin{equation}\label{positive}
                    1-k(d-k)>0 .
\end{equation}

Write $R=F C_l$. For every such $u$ the product $B P(u)R^{-1}=P(v)C_{a'}^{-1}$ is integral unimodular projectively. Taking ratios at $u$ and $ue$ shows that $R T_e R^{-1}$ is integral unimodular for every $e\in A$. Taking the two ratios for $l,l+d$ yields the same conclusion for $R U_d R^{-1}$ and $R L_d R^{-1}$. These conjugates have determinant one, so their actual entries are integers. For a primitive matrix representing $R$, the off-diagonal entries of the two conjugates, up to signs, are $d$ times the four squared matrix entries divided by its determinant. Primitivity gives
\begin{equation}\label{divide}
                       m(B)=m(R)=m(F)\mid d .
\end{equation}

If $d<l$, write $k=t/s$ in lowest terms, $s>0$, $t<0$. The integral matrix $sF$ is primitive, so $m(F)=s^2+t^2-dst>d$, contrary to \eqref{divide}. If $d=l$, then $k=0$ and $m(F)=1$. If $d>l$, then $k>(d-l)/2$ and $d-k>l$. Hence $k(d-k)>1$ when $l\ge2$ or $d-l\ge2$, contradicting \eqref{positive}. The remaining case $l=1,d=2$ gives $k=M/(M+1)$ and $(M+1)^2(1-k(2-k))=1$. Again $m(F)=1$.
\end{proof}

Every integral unimodular map acts locally at irrationals by replacing a finite prefix, allowing integer parts. Indeed integer translations, reciprocation and negation generate the group by the Euclidean algorithm. On positive numbers reciprocation inserts or deletes the leading integer digit, with the initial zero convention. Negation reduces to integer translation and
\[
 1-[0;a_1,a_2,\ldots]=
 \begin{cases}
 [0;1,a_1-1,a_2,\ldots],&a_1\ge2,\\
 [0;a_2+1,a_3,\ldots],&a_1=1.
 \end{cases}
\]
The required finite choices are locally constant at each irrational. When source and image belong to $K_A$ the corresponding prefixes use digits in $A$. Compactness and finite refinement give a finite prefix partition. This proves the self-embedding conclusion, including clopenness. It applies also to a map defined only on a cylinder, by first precomposing with that cylinder's prefix.

\section{Recovering the alphabet from periodic multipliers}

Now let $\delta_A=\delta_D$ and assume $A\preccurlyeq D$. By the branch theorem and Lemma~\ref{onto} we have a rational projective equivalence $B$ between nonempty relatively clopen pieces $U\subset K_A$, $V\subset K_D$. In detail, restrict a rational embedding to the preimage of a cylinder contained in its image.

A local equivalence here is the restriction of a $C^1$ diffeomorphism between open intervals carrying one relatively open neighborhood in the Cantor set onto another. Two infinite strings are tail equivalent if suffixes obtained by deleting possibly different finite prefixes are identical. In either $U$ or $V$ this is exactly the relation generated by local equivalences. One direction is immediate by prefix replacement. Conversely one may restrict a local map to a sufficiently small cylinder, precompose with its prefix and apply the self-embedding conclusion. Conjugating these local maps by $B$ and $B^{-1}$ gives a bijection of tail classes. Every class meets any nonempty relatively open piece by prepending a word.

At a point $x$ consider the set of signed derivatives of local smooth equivalences fixing $x$. This set is unchanged by conjugacy, by the chain rule. If $x$ is not eventually periodic, only derivative one occurs, since a prefix replacement fixing $x$ cannot change the length of the prefix. Derivatives of maps agreeing on a neighborhood in the Cantor set coincide at its points by taking limits along that perfect set.

An eventually periodic class corresponds to a primitive cyclic word $w$, meaning a word of minimal period taken up to cyclic rotation. Put $e_w=(-1)^{|w|}$, and let $\rho_w>1$ be the positive dominant eigenvalue of $P(w)$. The signed derivative group is
\[
                    \{(e_w\rho_w^{-2})^j:j\in\Z\}.
\]
Indeed at the pure periodic point the branch $P(w)$ fixes the point and has derivative $e_w\rho_w^{-2}$ by the denominator formula. For $\omega=w^\infty$ the fixing replacement of the first $n$ digits by the first $n+j|w|$ has matrix $P(w)^j$, by periodicity for $j\ge0$ and inversion for $j<0$. Every length change fixing the string is a multiple of the minimal period, and rotating the period conjugates its matrix. Prepending or stripping a transient prefix is a local equivalence preserving the derivative group. All powers are available as germs, including inside the specified clopen pieces.

The derivative of largest modulus strictly below one therefore recovers $e_w$ and $\rho_w$, hence also $\tr P(w)=\rho_w+e_w/\rho_w$. Consequently the two alphabets have the same counts of primitive cyclic words of each signed determinant and trace. Each count is finite by Fibonacci growth. At determinant $-1$ and trace $a$, one-letter words contribute exactly $\mathbf 1_{\{a\in A\}}$. Every remaining word has odd length at least three, and all its digits are strictly smaller than $a$. Indeed the bottom right continuant of length at least three is strictly greater than every digit by the continuant recurrence, and the other diagonal entry is nonnegative. Induction on the positive integer $a$ now recovers membership of every digit from the trace counts. This proves $A=D$ and completes Theorem~\ref{main}.

\section{Examples and consequences}

The embedding criterion is sensitive to the digits themselves. There is a disjoint-alphabet embedding
\[
                        \{2,6\}\preccurlyeq\{1,3,4,12\}.
\]
Indeed $x\mapsto x/2$ doubles odd-position digits and halves even-position digits when these are even. This follows by successively taking reciprocals, or from the two states $x/2$ and $2x$.

In the opposite direction, with $A=\{2,3\}$ and $D=\{1,2,4\}$,
\[
                     \delta_A<1/2<\delta_D,\qquad A\not\preccurlyeq D .
\]
The dimension comparisons follow by summing the square roots of the maximum branch derivatives for $A$ and the minimum ones for $D$ on $[0,1]$. These sums are $1/2+1/3<1$ and $1/2+1/3+1/5>1$, respectively, so the pressure in Section 2 has opposite signs.

For a proof of nonembedding it suffices to exclude a rational projective embedding $B$. A unimodular one preserves eventual tails and cannot remove a recurring digit 3. For $m=m(B)\ge2$, take a primitive integral representative. Modulo $m$ the semigroup of prefix matrices is a group by finiteness. It contains the reduction of $\SL_2(\Z)$ since the two shears have step one. By Smith form some primitive integral vector is killed by $B$ modulo $m$. Complete it as the second column of an integral determinant-one matrix. Thus there are arbitrarily long prefixes $u$ whose second column $(p,q)^{\mathsf T}$ has $B(p,q)^{\mathsf T}$ divisible by $m$. To increase the length repeat an identity word modulo $m$.

Follow each prefix by the digit 3 and any infinite allowable tail, giving $x$. Put $\kappa_x(p/q)=(q^2|x-p/q|)^{-1}$. The convergent formula gives $\kappa_x(p/q)>3+1/4$. The gcd of the entries of $B(p,q)^{\mathsf T}$ is exactly $m$, since it divides $m$ by the adjugate identity. Direct subtraction, with bottom row $(c,d)$ of $B$, gives for the reduced image
\[
 \kappa_{Bx}(B(p/q))=m \kappa_x(p/q)\frac{|cx+d|}{|cp/q+d|}.
\]
The last ratio tends uniformly to one. The result is eventually greater than six, impossible for any reduced approximation to a point of $K_D$ by the same bound used in Lemma~\ref{compact}. Theorem~\ref{main} therefore yields a uniform Assouad dimension gap even though the target has strictly larger dimension.

\begin{cor}
For $r=|A|\ge2$ the restrictions of interval diffeomorphisms carrying $K_A$ onto itself form the order-preserving Thompson group $F_{r^2}$. There is no decreasing such diffeomorphism. The homeomorphisms of $K_A$ locally induced by $C^1$ interval diffeomorphisms form $V_r$.
\end{cor}
\begin{proof}
Use the tree-pair description by finite complete prefix codes. Each prefix replacement has derivative sign determined by the parity difference of the two prefix lengths, since each $T_a$ reverses orientation. For increasing maps split pairs of odd length on both sides simultaneously into their children. All lengths are then even. Ordered prefix replacements on the $r^2$ two-digit branches, ordered by position on the line, give precisely $F_{r^2}$. They extend smoothly across intervening gaps by prescribing a positive smooth derivative equal to the branch derivatives near the ends and with integral the target gap length. Short collars and a small positive baseline leave room for a positive interior bump. Arbitrary permutations of the code with local diffeomorphic extension give $V_r$ by the same prefix description.

For a decreasing bijection all pairs have opposite depth parity. Splitting pairs with odd source length makes every source length even and every target length odd. A complete even code has $1\bmod(r^2-1)$ leaves, and a complete odd code has $r\bmod(r^2-1)$ by separating the first digit. The counts cannot coincide.
\end{proof}

Smooth Cantor symmetries with Thompson-like groups have been studied in other geometric settings, for example by Funar and Neretin \cite{FN}. Here the digit flips determine the arity, and the gap calculation is what removes the congruence condition from the prefix classification. This argument makes no assertion about equality or distinctness of the numbers $\delta_A$ for different alphabets in the absence of a map.

\paragraph{Why a nonzero derivative matters.}
There are homeomorphisms with $C^\infty$ extensions as functions that do not belong to $V_r$. To see this, group digits in pairs and write $L$ for the leftmost pair in spatial order, with fixed point $\alpha$. Map the shell $[L^n]_A\setminus[L^{n+1}]_A$ onto the union of shells with indices $n^2,\ldots,(n+1)^2-1$. There are $(2n+1)(r^2-1)$ target leaves. On the source split $2n$ leaves successively, starting with the $r^2-1$ initial children in the shell. This gives the same number of leaves with maximum depth $3n+1$ pairs. Match the leaves in spatial order by prefix replacement, and fix $\alpha$. This defines a homeomorphism.

Take a smooth cutoff $\chi$ compactly supported in $(0,1)$ equal to one on $I_A$. For each matched pair $u\mapsto v$ add to the constant $\alpha$ the function
\[
      \chi(P(u)^{-1}t)\big(P(v)P(u)^{-1}t-\alpha\big)
\]
on $P(u)(0,1)$, extended by zero. The open supports are disjoint by prefix freeness. At shell $n$ derivatives of each fixed order $j$ are bounded by $C_j\exp(C'_j n-c n^2)$. Indeed derivatives of order $k\ge1$ of the inverse prefix on this support cost $O_k(q_u^{2k})$ by the fractional linear formula. All positive order derivatives of the output branch are $O_k(q_v^{-2})$ on the cutoff interval, and its values differ from $\alpha$ by $O(\lambda_{L^{n^2}})$. There are only $O(n+1)$ terms per shell. The sum is smooth with derivative zero at $\alpha$, which no finite prefix replacement can have even along $K_A$.

\end{document}